\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[hmargin=1in,vmargin=0.93in]{geometry}
\definecolor{ink}{HTML}{173F67}
\definecolor{cut}{HTML}{006B60}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Irredundancy and Extremal Staircases in Five-Variable Information Inequalities},
  pdfauthor={Junho Yeo}]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\ph}{\varphi}

\newcommand{\gridpoint}[2]{\put(#1,#2){\makebox(0,0){$\bullet$}}}
\newcommand{\outside}[2]{\put(#1,#2){\makebox(0,0){$\circ$}}}
\newcommand{\examplegrid}{%
  \gridpoint{10}{10}\gridpoint{30}{10}\gridpoint{50}{10}\gridpoint{70}{10}%
  \gridpoint{10}{30}\gridpoint{30}{30}\gridpoint{50}{30}%
  \outside{10}{50}\outside{10}{70}\outside{30}{50}}
\begin{document}
\title[Irredundancy and extremal staircases]{Irredundancy and Extremal Staircases in\\ Five-Variable Information Inequalities}
\author{Junho Yeo}
\address{Independent Researcher}
\email{i@junho.io}
\urladdr{https://orcid.org/0009-0005-7827-6941}
\date{Preprint v1.0, December 24, 2026}
\begin{abstract}
We determine which inequalities in two families of Csirmaz and
Csirmaz are individually necessary over the five-variable Shannon cone.
In the first family they are indexed by strict positive-normal cuts of
a triangular grid; in the second every index is necessary. Each such
inequality defines a facet of the relaxation even with all relabellings
and the prescribed four-variable substitutions present. Explicit integer
polymatroids violate one selected inequality by one unit and satisfy
all the others. We also give linear sections of two projections.
For the first family, three legal one-cell changes certify every failure
of strict separation. A new extremal staircase that survives one more
level persists forever. These survivors are triangular partitions, giving
the conjectured count A103116 via the work of Elizalde and Galv\'an.
\end{abstract}
\maketitle

\section{The coefficient problem}

At level four, fifteen new staircases give extremal triples, but only
thirteen still do so at level five. What causes the loss? Csirmaz and Csirmaz \cite[\S\S8--9]{cc} identified two local
reductions and asked whether they detect every failure of extremality.
They also asked for a proof of the observed count of new staircases that
survive. We give a geometric test that answers both questions.

Use the indexing of \cite[Definitions 3 and 4]{cc}. Set
\[
 D_n=\{(i,j)\in\Z_{\ge0}^2:i+j<n\}\quad(n\ge1),\qquad
 D_\infty=\Z_{\ge0}^2.
\]
A \emph{lower set} contains every coordinatewise predecessor of each of
its cells. For a finite nonempty lower set $S\subseteq D_n$ put
\begin{equation}\label{eq:triple}
 v_S=(\alpha_S,\beta_S,\gamma_S)
   =\sum_{(i,j)\in S} w_{ij}(1,i,j),\qquad
   w_{ij}=\binom{i+j}{i}.
\end{equation}
To recall where these coordinates occur, let $I$ denote mutual
information, with conditioning indicated by a vertical bar. Write
\begin{align*}
 J_X&=I(A;X\mid B)+I(B;X\mid A),\\
 \Delta&=I(A;B\mid C)+I(A;B\mid D)+I(C;D)-I(A;B).
\end{align*}
The first family \cite[Theorem 1, (30)]{cc} takes the form
\begin{equation}\label{eq:family}
 I(A;B\mid Z)+\alpha_S(\Delta+J_Z)+\beta_S J_C+\gamma_S J_D\ge0 .
\end{equation}

Following \cite[(57)]{cc}, a triple is \emph{superseded} if a finite convex
combination of other distinct triples in the same domain has at least as
large a first coordinate and no larger second or third coordinate.
Equality in all three coordinates is allowed. A triple is \emph{extremal}
if it is never superseded. The singleton at the origin supersedes the
empty set, which we omit.

This order tests redundancy in \eqref{eq:family}. If $\Delta+J_Z\ge0$,
all terms are nonnegative. Otherwise the convex combination of the
superseding inequalities has a weakly smaller left side since $J_C,J_D\ge0$.
The converse is less immediate: an exposed coefficient triple need
not a priori give an indispensable inequality on actual polymatroids.
Other permutations or the second family may intervene.

Theorem~\ref{thm:main} settles the local criterion for arbitrary positive
weights. For the binomial weights, Theorem~\ref{thm:facets} then lifts
the coefficient classification to individual facets of the five-label
relaxation and treats the entire second family as well. For example,
the 26 extremal triples at level four account for 780 labelled facets,
with another 480 from the second family. Our results do not identify
facets of the entropy cone or settle sufficiency for copy extensions.
Theorem~\ref{thm:count} proves the survival assertion, and the appendix
counts bounded faces of the coefficient polyhedron.

\section{Local reductions and strict separation}

A \emph{horizontal staircase} has columns $0,\ldots,k$, with column $i$
consisting of $0\le j\le c_i$, where
\[
 c_k=0,\qquad c_i-c_{i+1}\in\{0,1\}\quad(0\le i<k).
\]
Its length in \cite[\S8]{cc} is $k$ and its width is $k+1$. A vertical
staircase is a transpose. For a horizontal staircase take three cells
$z_r=(i_r,j_r)$ with $i_1<i_2<i_3$ and $j_1>j_2>j_3$.
In a PNP reduction the three changes are insertion, deletion, insertion.
In an NPN reduction they are deletion, insertion, deletion. Each change
is made \emph{separately} to the original staircase. All three results
must be horizontal staircases in the same domain, and their triples must
supersede the original triple \cite[Definition 5]{cc}. A staircase is
\emph{irreducible} if neither reduction exists.

Call $S$ a \emph{strict cut} if some $a,b>0$ and $t>0$ satisfy
\begin{equation}\label{eq:cut}
 ai+bj<t\quad ((i,j)\in S),\qquad
 ai+bj>t\quad ((i,j)\in D_n\setminus S).
\end{equation}

\begin{theorem}\label{thm:main}
For $1\le n\le\infty$, a finite nonempty lower set $S\subseteq D_n$
has an extremal triple if and only if it is a strict cut. Each such triple
has a unique indexing set, which is a horizontal or vertical staircase.
For a horizontal staircase these conditions are equivalent to
irreducibility, and one can take $0<a<b$. Transposition gives the
vertical assertion.
\end{theorem}

For binomial weights, \cite[Corollary 2]{cc} gives the staircase condition
for extremality. To prove the converse for irreducible staircases we
vary the direction of the line to find three legal changes.

\begin{proof}
First suppose $n$ is finite. A strict cut uniquely maximizes
\[
 t\alpha_S-a\beta_S-b\gamma_S=\sum_{(i,j)\in S}w_{ij}(t-ai-bj)
\]
even among all subsets, since it consists of precisely the positive terms
and there are no ties. This proves extremality and uniqueness. Extremality
rules out a reduction.

Transpose the axes if necessary, moving any asymmetric weights with
their cells. After a small perturbation preserving the finitely many
strict signs, we can write the cut as $qi+j<t$ with $0<q<1$.
The column tops under the line drop by zero or one at each step. Clipping
them at $n-1-i$ preserves this property since the pointwise minimum of
two such sequences has the same property. The last occupied column has
top zero, for otherwise its next column would also be occupied. Thus
every strict cut has a staircase orientation.

Now suppose $S$ admits no strict cut. If $S$ is horizontal, it suffices
to assume that no cut with $a<b$ exists. Both the singleton and $D_n$
admit such cuts, so we may exclude them. For $0\le u\le1$ give a cell
the score $s_u(i,j)=ui+(1-u)j$. Put
\[
 F(u)=\max_{z\in S}s_u(z),\qquad
 G(u)=\min_{z\in D_n\setminus S}s_u(z),\qquad f=F-G .
\]
Work on $[0,1]$ for a general lower set and on $[0,1/2]$ in the
horizontal case. On the chosen interval $f\ge0$, including the endpoints
by continuity. It is the maximum of the affine functions
$s_u(x)-s_u(y)$ over inside cells $x$ and outside cells $y$.
Call a cell \emph{active} if it attains its respective extremum. A
difference is active precisely when both its cells are active.

\smallskip
\noindent\emph{An interior minimum.}
At $u=0$ each active inside cell is at least as high as each active
outside cell. It must therefore be strictly to its left by downward
closure. All active differences have negative slope, since their slopes
are $(i_x-i_y)-(j_x-j_y)$. For a general lower set the right endpoint
is $u=1$, where the two coordinates exchange roles and the slopes are
positive. In the horizontal case, at $u=1/2$ the
sequence $i+c_i$ is nondecreasing and ends at $k$. An outside cell in
or to the right of a maximizing column has coordinate sum greater than
$k$. Thus every active outside cell is strictly left of every active
inside cell, hence strictly higher. Again all active slopes are positive.
Thus moving slightly inward from either endpoint decreases $f$. By
continuity, $f$ has an interior minimum $u_*$.

\smallskip
\noindent\emph{Three alternating cells.}
At $u_*$ no active inside and outside cells share a column, since the
outside cell would then score strictly more. Whenever an active outside
cell is left of an active inside cell, it is strictly higher by downward
closure. Whenever an active inside cell is left of an active outside
cell, it is strictly higher by $F\ge G$ and $u_*>0$. Hence the slope of each active difference is nonzero and has the
same sign as $i_x-i_y$.
Both signs occur at the minimum. Otherwise a small move would decrease
every active difference while the finitely many inactive differences
remain below the minimum. In increasing column order the two
types must therefore form at least three blocks. Choose one cell from
each of three consecutive blocks. Their heights strictly decrease.

\smallskip
\noindent\emph{Legality of the changes.}
Positive score coefficients ensure that each active inside cell is
maximal in $S$ and each active outside cell is minimal in its complement.
Deleting or inserting it preserves the lower-set property. For a horizontal
staircase divide the score by $1-u_*$ to obtain $qi+j$ with $0<q<1$.
At an inside maximum $(i,c_i)$ the preceding column, if present, must
have equal height and the next, if present, must be one lower. Otherwise
a neighboring top scores more. Deletion preserves the staircase, including
when it drops a final column with a level predecessor.

An outside minimum beyond the columns can only be $(k+1,0)$. Within
the columns it is $(i,c_i+1)$. A level predecessor would give a cheaper
outside cell to the left. A drop to the right would give the cheaper
outside cell $(i+1,c_i)$ of the same coordinate sum, still in $D_n$.
For $i=k$ the same comparison uses $(k+1,0)$. Thus a top insertion
has a preceding drop if $i>0$ and a level step to the right. Each
insertion preserves the staircase.

\smallskip
\noindent\emph{Supersession.}
Write $\lambda=(i_3-i_2)/(i_3-i_1)$, so that
$i_2=\lambda i_1+(1-\lambda)i_3$. Average the three modified triples
with masses proportional to
\[
 \lambda/w_{z_1},\qquad 1/w_{z_2},\qquad (1-\lambda)/w_{z_3}.
\]
Write $M$ for the sum of these masses and $\delta_\gamma$ for the
change in $\gamma$. With $\epsilon=1$ for PNP and $\epsilon=-1$ for
NPN, the change in the averaged triple, multiplied by $M$, is
\[
 \epsilon\bigl[\lambda(1,i_1,j_1)-(1,i_2,j_2)
                     +(1-\lambda)(1,i_3,j_3)\bigr].
\]
The first two coordinates cancel. For PNP the two outer scores are
$G(u_*)$ and the middle score is $F(u_*)$. For NPN these roles
and the signs of the changes both reverse. Consequently
\[
 M(1-u_*)\,\delta_\gamma=G(u_*)-F(u_*)\le0 .
\]
Each individual change alters $\alpha$. Thus the three triples supersede
$v_S$, even in the equality case of \cite[Lemma 11]{cc}.
For an arbitrary lower set this proves supersession by three other lower
sets. For a horizontal staircase the same certificate gives a permitted
reduction.

Finally, for a finite $S\subset D_\infty$, choose a finite level
containing $S$ and every minimal excluded cell. There are only finitely
many such cells since each is a unit step from $S$. A positive-normal
cut at this level works in the entire quadrant, as every excluded cell
dominates a minimal one. A reduction at this level also remains valid.
This proves the assertions for $D_\infty$.
\end{proof}

\section{Individual inequalities in the five-label cone}\label{sec:cone}

Fix the labelled ground set $E=\{A,B,C,D,Z\}$. A polymatroid is a
nondecreasing submodular function $f:2^E\to\R$ with $f(\varnothing)=0$.
Use $I(a;b\mid c)=f(ac)+f(bc)-f(c)-f(abc)$, with concatenation
denoting union. For a permutation $(a,b,c,d,z)$ of $E$ write
\[
 [abcd]=I(a;b\mid c)+I(a;b\mid d)+I(c;d)-I(a;b),\quad
 J_i=I(a;i\mid b)+I(b;i\mid a),\quad H_i=I(a;b\mid i).
\]
Write $\delta=[abcd]$ and $F=[acbd]$.

Let $K_n$ be the cone of polymatroids satisfying, for every permutation,
\begin{align}
 H_i+\alpha_S(\delta+J_i)+\beta_SJ_c+\gamma_SJ_d&\ge0,
       && S\subseteq D_n,\label{eq:I}\\
 H_i+\ell(F+J_i)+\tbinom{\ell}{2}J_c&\ge0,
       &&1\le\ell\le n,\label{eq:II}
\end{align}
where $S$ is a finite nonempty lower set and $i=z,c,d$. These are
\cite[(30), (43)]{cc} and their substitutions in \cite[\S6]{cc}.
We include both substitutions even at the top level, rather than
stopping them one generation earlier. When $n=\infty$, all finite
indices are used. We call $i=z$ the \emph{unsubstituted} case.
The cone is a relaxation defined by explicit inequalities; no copy
extension, grouping or additional conditioning is imposed.

\begin{theorem}\label{thm:facets}
At every level, including infinity, an unsubstituted row of
\eqref{eq:I} defines a facet of $K_n$ if and only if its index is a
strict cut. Every unsubstituted row of \eqref{eq:II} defines a facet.
For each such facet there is an integer polymatroid giving value $-1$
on the row and nonnegative values on every other row, after identifying
copies of the same inequality. Among these facet rows the only identifications are swapping
$a,b$ and swapping $c,d$ with transposition of $S$ in \eqref{eq:I}.
Thus for finite $n$ exactly $30R_n+120n$ distinct facets are contributed
by the unsubstituted rows, where $R_n$ is given in \eqref{eq:R}.
The infinite cone is not polyhedral.
\end{theorem}

We first give linear sections for two projections. Unless otherwise
specified, coordinates are evaluated at the identity ordering
$(A,B,C,D,Z)$. Put $u_+=\max(u,0)$ and
\begin{align*}
 \mathcal P_n(x,y,t)&=\sum_{(i,j)\in D_n}\binom{i+j}{i}(t-ix-jy)_+,\\
 Q_n(x,t)&=\sum_{0\le j<n}(t-jx)_+ .
\end{align*}
The sums may take the value $+\infty$. Here and below these formulas
are used for nonnegative arguments only.

\begin{proposition}\label{prop:sections}
The nonnegative parts of the images of $K_n$ under the maps
\[
 \pi_1=(H_z,J_c,J_d,-\delta-J_z),\qquad
 \pi_2=(H_z,J_c,-F-J_z)
\]
are respectively
\[
 \{(h,x,y,t)\ge0:h\ge \mathcal P_n(x,y,t)\},\qquad
 \{(h,x,t)\ge0:h\ge Q_n(x,t)\}.
\]
Each image has a linear right inverse on the indicated region.
\end{proposition}

\begin{proof}
Necessity follows by maximizing the subtracted score: in the first
family the positive cells form a lower set, and in the second the
positive summands form an initial segment. At infinity take suprema
over finite levels. Both bounds imply $h\ge t$.

For $U\subseteq E$, write $r_U(T)=\ind_{\{U\cap T\ne\varnothing\}}$.
On $r_U$, $I(a;b\mid i)$ equals one precisely when $a,b\in U$ and
$i\notin U$, and is zero otherwise. The bracket $[abcd]$ equals one
if $a,b\in U$ and $c,d\notin U$, or if $c,d\in U$ and
$\{a,b\}\not\subseteq U$; otherwise it is zero. In particular each
coverage rank is nonnegative on both brackets.

Given a set $\mathcal P$ of exceptional pairs, let $b_{\mathcal P}$ be
zero on the empty set, two on singletons, three on ordinary pairs and
four on exceptional pairs and all larger sets. Its successive increments
are $2$, then $1$ or $2$, then $0$ or $1$, then $0$, proving monotonicity
and diminishing returns. Set
\begin{align*}
 W&=b_{\{CD,CZ,DZ\}}+r_{CZ}+r_{DZ},&
 U&=r_{ABDZ}+r_{ABCZ},\\
 V&=b_{\{BD,DZ\}}+r_{AD}+r_{ABZ}+r_{CDZ}.&&
\end{align*}
The first exceptional rank and the three coordinate atoms in the
first line below are from \cite[p.~28]{cc}; the extra terms control
competing permutations and substitutions. Our sections are
\begin{align}
 f_1&=h r_{ABCD}+x r_{AC}+y r_{AD}+tW+hU,\label{eq:section1}\\
 f_2&=h(r_{ABCD}+r_{ABZ})+x r_{BC}+tV.\label{eq:section2}
\end{align}
Substitution gives $\pi_1(f_1)=(h,x,y,t)$ and $\pi_2(f_2)=(h,x,t)$.
For clarity we give the entire sign check below. On $b_{\mathcal P}$,
writing $e_{ij}=\ind_{\{ij\in\mathcal P\}}$, we have
\begin{equation}\label{eq:sign}
 H_i=e_{ai}+e_{bi},\qquad J_i=2e_{ab}+e_{ai}+e_{bi},\qquad
 \delta=e_{ac}+e_{bc}+e_{ad}+e_{bd}+e_{ab}-e_{cd}.
\end{equation}
Hence a bracket is negative precisely when the four labels induce just
its second pair as an exceptional edge, and then it is $-1$.

For $W$ this leaves the first pair $AB$ and the second pair in
$\{CD,CZ,DZ\}$. The last two possibilities are cancelled by the two
added atoms. Thus $\delta(W)<0$ precisely at
$\{a,b\}=AB,\ \{c,d\}=CD$; call these orders marked. There $H_c(U)$
and $H_d(U)$ are both one. Likewise $F(W)<0$ requires
$\{a,c\}=AB,\ \{b,d\}=CD$. In those orders $J_z(W)\ge1$ by
\eqref{eq:sign}, and $J_c(U),J_d(U)\ge1$ by the coverage formula.
Consequently every crossed bracket plus its indicated $J_i$ is
nonnegative on $f_1$. For the ordinary bracket only marked orders
need consideration. Swapping $a,b$ preserves the row; swapping $c,d$
transposes the index. The unsubstituted row now follows from the
bound on $\mathcal P_n$. For either substitution, $H_i(f_1)\ge h$,
$\delta(f_1)+J_i(f_1)\ge-t$, and the unchanged coefficients of
$J_c,J_d$ give the same bound.

For $V$, a negative bracket must initially have second pair $BD$ or
$DZ$. In the first case the other pair must be $AC$, in the second
it must be $AC$ as well: the remaining exceptional edge prevents
using $Z$ or $B$, respectively. But $r_{CDZ}$ cancels the latter
case. Thus the only possible negative bracket on $V$ has first pair
$AC$ and second pair $BD$. For $\delta$ this gives
terms $J_B,J_D,J_Z$ with first pair $AC$; they are positive from
$r_{ABZ},r_{AD},r_{ABZ}$, respectively. For $F$ the four remaining
orders have the following values, from \eqref{eq:sign} and the atoms:
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$(a,b,c,d,z)$ & $F$ & $J_c$ & $J_d$ & $J_z$ & $H_c$\\
\midrule
$ABCDZ$ & $-1$ & 0 & 2 & 0 & 1\\
$ADCBZ$ & $-1$ & 1 & 2 & 3 & 1\\
$CBADZ$ & $-1$ & 1 & 2 & 2 & 0\\
$CDABZ$ & $-1$ & 1 & 1 & 1 & 1\\
\bottomrule
\end{tabular}
\end{center}
Thus $\delta+J_i$ is always nonnegative on $V$, and $F+J_i$ is
nonnegative except at the identity with $i=z,c$. There the unsubstituted
row follows from the bound on $Q_n$; for $i=c$ use $H_c(f_2)\ge h$
from $r_{ABZ}$ and $F(f_2)+J_c(f_2)\ge-t$. This proves sufficiency.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:facets}]
Let $S$ be a strict cut. Choose positive integers $p,q,t$ giving its
separation. Indeed only the maximal included and minimal excluded
cells need to be tested, even at infinity, so rational approximation
and common scaling suffice. Set
\[
 m(T)=t\alpha_T-p\beta_T-q\gamma_T,\qquad M=m(S).
\]
The origin gives $M\ge t$, and every other index has $m(T)\le M-1$
by integrality and strict separation. Take
\[
 f=(2M-1)r_{ABCD}+2p r_{AC}+2q r_{AD}+2tW+4MU .
\]
Every marked unsubstituted row has value $2M-1-2m(T)$, after
transposing $T$ as necessary. The exceptional value $-1$ therefore
occurs only for the stated copies. In the proof of
Proposition~\ref{prop:sections}, the correction $4MU$ now ensures
$H_c,H_d\ge4M$ at marked orders and covers even the maximum score
$2M$ in either substitution. It also covers the crossed deficit $2t$
whenever required. All other rows are nonnegative.

To separate index $k$ of \eqref{eq:II}, take $f_2$ in
\eqref{eq:section2} with
\[
 h=k^2-1,\qquad x=2,\qquad t=2k-1 .
\]
At the identity the row of index $\ell$ has value
\[
 k^2-1-\ell(2k-1)+2\tbinom{\ell}{2}=(\ell-k)^2-1 .
\]
The only remaining exceptional case in the sign check, $i=c$,
gains at least $t$ since $H_c(V)=1$ and $H_c(r_{ABZ})=1$.
This proves the claimed separation, including $k=1$. Relabelling
gives all targets. The four marked orders in the first construction
give identical rows upon transporting the index as stated, by symmetry
of the binomial weights. Each such class has exactly four indexed
members; the crossed classes are singletons. No further positive
proportionalities are possible for the separated rows.

For the facet assertion we work in the $31$ nonempty set coordinates.
The rank $g=\sum_{\varnothing\ne T\subseteq E}r_T$ is interior to $K_n$,
uniformly in $n$. Indeed each elemental Shannon inequality is strict:
a singleton atom witnesses each final increment and a two-label atom
witnesses each conditional mutual information. All brackets are
nonnegative on $g$, and all $J_i$ are positive there. Thus $g$ is
interior even to the cone given by the Shannon inequalities and the
finitely many conditions $\delta+J_i,F+J_i\ge0$ in every order.
After deleting the target and its copies, the same interior ball about
$g$ belongs to the enlarged cone. Joining this ball to the separating
witness shows that the segment from $g$ to the witness meets the target
hyperplane in the interior of that enlarged cone. Hence the target
supports a face of dimension $30$, also for an infinite system.

Conversely, a non-cut has the three-change certificate from
Theorem~\ref{thm:main}. The weighted average keeps $\alpha,\beta$
and does not increase $\gamma$. Thus its row is a positive combination
of the modified rows plus a nonnegative multiple of $J_d$.
At equality each modified row vanishes. Their functionals cannot all
be proportional: their $H_z$ coefficients are one and their
$\alpha$ coordinates differ. The four coordinates are independent by
the four ranks $r_{ABCD},r_{AC},r_{AD},W$ in \eqref{eq:section1}.
This excludes a facet, and proves the count. Infinitely many distinct
facets exclude polyhedrality.
\end{proof}

In fact $K_\infty$ is not semialgebraic. Otherwise its boundary would
be contained in the zero set of a nonzero polynomial: take the product
of the nonzero polynomials in a finite Boolean description, since all
their signs are locally constant off that set. The polynomial would
vanish on a relatively open piece of each facet hyperplane, hence on
the entire hyperplane by polynomial identity. Each defining linear
form would divide the polynomial, contradicting the infinitely many
distinct facets. This conclusion concerns only the specified relaxation,
not the entropy cone or a cone defined by copy extensions.

\section{Which new staircases survive?}

A staircase is \emph{new at level $m$} if $D_m$ is the first triangle
containing it and it is extremal there. It \emph{survives} if it is still
extremal in $D_{m+1}$. For a horizontal staircase, $i+c_i$ is
nondecreasing and ends at $k$. Hence
\begin{equation}\label{eq:index}
 \text{length } k
 \quad\Longrightarrow\quad
 \text{first level } m=k+1
 \quad\Longrightarrow\quad
 \text{survival test in } D_{k+2}.
\end{equation}
This shifts the permanence test by one level relative to a literal
reading of \cite[Claim 6(i)]{cc} with $D_n$ defined by \cite[(27)]{cc}.
Figure~\ref{fig:example} shows why the extra level matters.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{tabular}{@{}c@{\qquad\qquad\qquad}c@{}}
\begin{picture}(100,96)
 {\color{cut}\linethickness{0.7pt}\qbezier(2,47)(44,36.5)(86,26)}
 \examplegrid
\end{picture}
&
\begin{picture}(100,96)
 {\color{cut}\linethickness{0.7pt}\qbezier(2,54)(50,30)(98,6)}
 \examplegrid
 \outside{10}{90}\outside{30}{70}\outside{50}{50}
 \outside{70}{30}\outside{90}{10}
\end{picture}\\[-2pt]
$D_4\qquad i+4j=7$ & $D_5\qquad i+2j=4$
\end{tabular}
\caption{Filled dots form the staircase with tops $(1,1,1,0)$.
The origin is at lower left. The left line strictly separates the two
sets of dots. The right line contains three alternating cells, including
the newly available $(4,0)$.}\label{fig:example}
\end{figure}

Indeed, in $D_5$ the cells $(0,2),(2,1),(4,0)$ give a PNP reduction.
Their binomial weights are $1,3,1$, so the three modified triples
average to the original one with coefficients $3/8,1/4,3/8$.

\smallskip
\begin{theorem}\label{thm:count}
Each survivor remains extremal at every later level. Let $H_m$ count
the horizontal survivors new at level $m$ and $A_m$ the survivors in
both orientations, counting each shape once. With $\varphi$ denoting
Euler's totient and $\varphi(1)=1$,
\begin{equation}\label{eq:count}
 A_m=2H_m-1=\sum_{d=1}^m(m+1-d)\varphi(d),\qquad m\ge1 .
\end{equation}
\end{theorem}
\begin{proof}
Take a horizontal survivor. By Theorem~\ref{thm:main} it has a strict
cut $qi+j<t$ in $D_{m+1}$ with $0<q<1$. The last occupied column
and the next excluded column give $q(m-1)<t<qm$. Every cell outside
$D_{m+1}$ has score at least $q(m+1)>t$. Thus the same cut works in
the full quadrant. Conversely, every global cut works already at its
first level and survives. This also proves permanence after transposition.

A triangular partition consists of the positive lattice points on or
below a line with positive intercepts \cite[Definition 2.1]{eg}. Translating
both indices by one identifies global cuts with nonempty triangular
partitions. Indeed a line containing cells of the diagram can be made
strict by shifting it slightly, using the positive gap to the finitely
many minimal excluded cells.

Theorem~\ref{thm:main} gives a horizontal or vertical orientation.
A horizontal staircase of width $m$ has height at most $m$.
Equality forces every step to be a drop, giving $D_m$. Transposition
reverses the roles of width and height. Thus $H_m$ counts triangular
partitions of width $m$ and height at most $m$, and only $D_m$ is
counted in both orientations at that level. Elizalde and Galv\'an
\cite[Lemma 7.3 and (14)]{eg} give exactly
\[
 H_m=\frac{1}{2}\left(1+\sum_{d=1}^m(m+1-d)\ph(d)\right).
\]
Their square counts at $m$ and $m-1$ \cite[Theorem 7.4]{eg}
also differ by $A_m$.
\end{proof}

Formula~\eqref{eq:count} gives A103116 \cite{oeis} at index $m$, with $A_0=0$, as conjectured
in \cite[(67)]{cc}. The two sequences following Table~7 in \cite[p.~29]{ccpre} start at length zero, hence at $m=1$.
The appendix gives an independent count via the finite coefficient polyhedra.

\begin{table}[htbp]
\centering
\caption{Extremal triples and the fate of new staircases.}\label{tab:counts}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Level $m$ & 1&2&3&4&5&6&7&8\\
\midrule
All extremal triples $R_m$&1&4&11&26&53&100&171&278\\
New extremal triples &1&3&7&15&29&53&89&143\\
Horizontal survivors $H_m$&1&2&4&7&12&18&27&38\\
Both orientations $A_m$&1&3&7&13&23&35&53&75\\
\bottomrule
\end{tabular}
\end{table}

\appendix
\section{Bounded faces at a finite level}\label{sec:faces}

For $1\le n<\infty$ define the full-dimensional polyhedron
\[
 P_n=\conv\{v_S:\varnothing\ne S\subseteq D_n
           \text{ a lower set}\}
       +\bigl((-\R_{\ge0})\times\R_{\ge0}^2\bigr).
\]
The cone encodes the comparisons in \cite[(57)]{cc}. A superseding
combination either expresses $v_S$ as a convex combination of other
points or places it on a nontrivial segment in a recession direction.
Thus every vertex is extremal. Conversely the functional of
Theorem~\ref{thm:main} exposes each extremal triple uniquely on $P_n$.

Put $T_j=j(j+1)/2$ for $j>0$ and $T_j=0$ otherwise. Write
$a_d=2\varphi(d)-\ind_{\{d=1\}}$.

\begin{proposition}\label{prop:poly}
The numbers $R_n$ of vertices, $E_n$ of bounded edges and $B_n$ of
bounded facets of $P_n$ satisfy
\begin{align}
 R_n&=n+2\sum_{d=1}^{n-1}\varphi(d)T_{n-d},\label{eq:R}\\
 B_n&=\sum_{d=1}^{n-1}a_d\bigl(T_{n-d}-T_{n-2d}\bigr),\qquad
 E_n=R_n+B_n-1.\label{eq:B}
\end{align}
For $r\ge2$ the number of bounded facets with $2r$ sides is
\begin{equation}\label{eq:polygon}
 \sum_{d=1}^{n-1}a_d
 \bigl(T_{n-(r-1)d}-2T_{n-rd}+T_{n-(r+1)d}\bigr).
\end{equation}
\end{proposition}
\begin{proof}
Every face of a polyhedron is exposed. A functional exposing a nonempty
bounded face must be strictly negative on every nonzero recession
direction, as equality would leave a ray optimal. Conversely these strict
signs give a bounded maximizing face. Normalize the functional to
$(t,-q,-1)$ with $q,t>0$. In this open parameter quadrant consider the
$L=T_n-1$ lines
\[
 t=qi+j,\qquad (i,j)\in D_n\setminus\{(0,0)\}.
\]
An optimal set contains every positive cell of $t-qi-j$ and excludes
every negative cell. The origin is always positive. The zero cells form
an antichain whose strict predecessors are positive, so any subset of
the ties can be chosen. Each realized sign pattern occupies a convex relatively
open cell and determines the maximizing face. Conversely the face determines
all maximizing lower sets by membership of their triples, so it recovers
which cells occur always, sometimes or never.

Chambers therefore give vertices and open line pieces give bounded
edges. At a crossing of $r\ge2$ parameter lines the face is a translate
of the Minkowski sum of the $r$ segments from zero to the tied vectors
$w_{ij}(1,i,j)$. These vectors are pairwise nonparallel in the plane
perpendicular to the normal. The resulting polygon has $2r$ sides,
since a supporting direction rotating in the plane is perpendicular
to each segment twice, one at a time. This is the local form of the
usual duality between arrangements and zonotopes \cite[\S1.4]{djs}.

Each crossing corresponds to a negative-slope line through at least two
cells of $D_n$. Its primitive lattice step is $(p,-s)$ for coprime
positive integers $p,s$. There are $a_d$ possible steps with
$d=\max(p,s)$, since for $d>1$ either coordinate can be $d$ and the other has $\ph(d)$ choices. At $d=1$ only $(1,-1)$ occurs. Pairs at distance
$h$ steps have the form
\[
 (i,j+hs),\ (i+hp,j),\qquad i,j\ge0,\qquad i+j<n-hd .
\]
There are $T_{n-hd}$ such pairs per step direction. A line containing
$r$ grid points has $\max(r-h,0)$ pairs at distance $h$, because the
triangle is convex. Subtracting the count for $h=2$ from that for $h=1$
counts each crossing once, giving $B_n$. The second difference at
$h=r$ counts exactly the lines of multiplicity $r$, proving
\eqref{eq:polygon}.

Each parameter line adds one chamber plus one per distinct intersection
with earlier lines. An $r$-fold crossing thus contributes $r-1$ in total,
the number of consecutive pairs on the corresponding grid line. Hence
\[
 R_n=1+L+\sum(r-1)=T_n+\sum_{d=1}^{n-1}a_dT_{n-d}
     =n+2\sum_{d=1}^{n-1}\ph(d)T_{n-d}.
\]
Splitting the lines at crossings gives $L+\sum r$ pieces, including
unbounded pieces of the parameter lines. This yields $E_n=R_n+B_n-1$.
\end{proof}

The all-direction count $L_n$ of lines determined by $D_n$
\cite[proof of Lemma 4.7, p.~173]{bgl} satisfies
$B_n=2L_n/3-(n-1)$ by \eqref{eq:B}. For example,
$(R_4,E_4,B_4)=(26,38,13)$.

\subsection*{A second count of the survivors}
Include the empty set by allowing $t<0$ in strict cuts $qi+j<t$
with $0<q<1$. Put $\sigma(i,j)=(i,n-1-i-j)$. The involution
$S\mapsto \sigma(D_n\setminus S)$ sends $(q,t)$ to $(1-q,n-1-t)$.
It toggles $(n-1,0)$, pairing cuts of width $n$ with the empty set and
all smaller horizontal cuts. By permanence there are $1+\sum_{m<n}H_m$
choices on the smaller side. Double this, remove the empty set, then
count both orientations and subtract the $n$ shared diagonals to obtain
\[
 R_n=2\left(1+2\sum_{m<n}H_m\right)-n
     =n+2\sum_{m<n}A_m .
\]
It follows that $(R_{m+1}-R_m-1)/2=A_m$, yielding \eqref{eq:count}
by \eqref{eq:R}. There are $R_n-\sum_{m<n}A_m=(R_n+n)/2$ new
extremal triples at level $n$. This proves the counts in Table~\ref{tab:counts}.

\subsection*{Finite checks}
The program \texttt{check.py} compares cuts with one-cell changes for all
$65{,}535$ horizontal staircases of widths $1$--$16$ at their first two
levels and for all $2{,}047$ nonempty lower sets through level 7.
It recovers the 71 sequences in \cite[Table~7]{ccpre}, checks face counts
and polygon sizes through level 17, and computes normal regions directly
from all lower-set triples through level 6 for three choices of weights.

The companion program \texttt{witness.py} checks both sign arguments
on all 120 orders, all 31 nonempty coverage atoms, and the integer
witnesses at levels one through five and crossed indices one through 100.

\section*{Use of AI tools}
AI tools assisted with literature searches, proof search, mathematical
derivations, implementation, formalization and drafting. The author
directed the work and is responsible for the mathematical claims.

\end{document}